\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Strictly local dissipation under exact thermal balance in spin chains},pdfauthor={Mark Gladden},pdfsubject={Research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\ran}{ran}

\DeclareMathOperator{\Gram}{Gram}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\vket}[1]{\lvert#1\rangle\!\rangle}
\newcommand{\vbra}[1]{\langle\!\langle#1\rvert}
\newcommand{\boundary}{\textbf{Scope.}\ }
\title{Strictly local dissipation under exact thermal balance in spin chains}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
For a uniform periodic XXZ spin chain with positive hopping on an even ring of at least 48 sites, exact Kubo--Martin--Schwinger (KMS) symmetry at any positive inverse temperature forces every jump in an individually four-site-local Lindblad representation to be scalar. The interaction and chemical potential are arbitrary real numbers; the local jumps may be nonlinear, complex, inhomogeneous, and redundant. The proof reduces this statement to imaginary-time escape from the space of compact particle clusters. In the three-particle sector, reflection at two momenta gives affine Krylov planes and non-eigenvector lines. A shortest-path moment witness and a classical exponential zero-counting argument exclude return, and occupation induction then eliminates every nonscalar local matrix entry. We also establish arbitrary-range free-chain scalarity under resolved population balance and a temperature-qualified interacting extension. Quantitative bounds measure generator defects per noise activity, not state-preparation error; their four-site constants are nonpractical. A separate exact two-site certificate gives a covariance bound of $7/900$. A two-hop calculation identifies the full local escape map's quadratic small-time coefficient for every ring of at least eight sites and arbitrary diagonal interactions. Lean verifies the abstract no-return step with supplied supported eigenfunctionals and a separate 48-site physical hopping-jet block. The all-volume physical theorem, KMS induction, and covariance bounds retain analytical proofs.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
A bath that acts on a few neighboring spins can sample collective energy modes. Exact thermal balance requires the forward and reverse rates to track their Boltzmann weights. These requirements need not be compatible when every effective jump has strictly bounded support. We ask when the incompatibility eliminates \emph{all} local dissipative noise, rather than merely preventing a particular construction from being a primitive Gibbs sampler.

Related obstructions concern distinct target states and locality assumptions. Zhang and Barthel exclude finite-support fermionic jumps, including nonlinear polynomials, that stabilize a nontrivial pure Fermi sea~\cite[Proposition 9.2]{ZhangBarthel2024}. Their proof uses the common-eigenvector condition imposed by purity. Carlen, Huse, and Lebowitz instead study Gibbs stationarity for a generator confined to a designated contact: ergodicity of the contact forces a commuting stationary state to factor, with nonergodic contacts treated separately~\cite[Theorem 1, Corollary 2, and Appendix A]{CarlenHuseLebowitz2024}. Tupkary and collaborators formulate trace-normalized positive-rate optimization, dual bounds, and XXZ contact tests~\cite[Section IV]{TupkaryEtAl2024}; Sarma and collaborators extend this framework to population and coherence conditions and multiple contacts~\cite[Eqs.~(34)--(39)]{SarmaEtAl2026}.

Here the target is faithful and the contacts may be distributed, overlapping, and arbitrary at every site. We assume global KMS symmetry, without requiring each local dissipator to fix the target. The conclusion is scalarity of every jump in the specified local representation. Neither the pure-state argument nor a single-contact factorization theorem directly gives this statement. For support length four on the uniform even XXZ ring, the proof controls signed three-particle interference through two momentum sectors, rather than positivity of the full many-particle heat kernel.

Strict support of the effective jumps is essential. Exact noncommutative Gibbs samplers with quasi-local jumps are established constructive results~\cite{ChenKastoryanoGilyen2023,ChenEtAl2025Nature,DingLiLin2025}; filtering can spread a local input operator. Scandi and Alhambra distinguish local microscopic coupling from effective jump tails and a renormalized target from the bare Gibbs state~\cite{ScandiAlhambra2025}. Hahn, Parameswaran, and Placke give an approximation protocol using local time-dependent ancilla couplings and resets~\cite[Sections III--IV]{HahnEtAl2026}. Its effective jumps are filtered Heisenberg evolutions, and its fixed-point error bounds depend on mixing time. Local implementation therefore does not imply strict support of exact KMS jumps.

\boundary The interacting theorem requires full KMS symmetry, not stationarity alone. The all-temperature four-site result concerns even rings and uniform bonds. It does not forbid physical thermalization or provide mixing-time, state-preparation, or practical approximation bounds. Section~\ref{sec:verification} specifies the formal verification scope.

\section{Model and thermal balance}\label{sec:model}
On $(\C^2)^{\otimes N}$, with periodic indices, put $a_x=\ket0\bra1_x$, $n_x=a_x^\dagger a_x$, and $Q=\sum_xn_x$. The central Hamiltonian is
\begin{equation}\label{eq:H}
H=\mu Q-t\sum_x(a_x^\dagger a_{x+1}+a_{x+1}^\dagger a_x)
 +V\sum_x n_xn_{x+1}.
\end{equation}
Here $t>0$ and $V,\mu\in\R$. More generally, the final term may be a real occupation-diagonal $D$ vanishing in sectors zero and one. Such a $D$ need not itself have geometrically local support.

We use the Schr\"odinger generator
\begin{equation}\label{eq:GKSL}
\mathcal L_*(X)=-i[G,X]+\sum_\alpha\left(J_\alpha XJ_\alpha^\dagger
 -\tfrac12\{J_\alpha^\dagger J_\alpha,X\}\right),
\end{equation}
where $G=G^\dagger$. An individually $R$-local representation means that each $J_\alpha$ is a matrix on one cyclic interval of at most $R$ sites, tensor identity outside it. Rates are absorbed into the jumps. Locations, overlap, matrix coefficients, channel count, and $G$ are otherwise unrestricted. It suffices to work with finite channel families; the same arguments apply to norm-convergent covariance sums. A single collective operator such as $Q=\sum_x n_x$ is not one bounded-interval jump.

For $\rho_\beta=e^{-\beta H}/\Tr(e^{-\beta H})$, $\beta>0$, the Heisenberg dual $\mathcal L$ is KMS symmetric when it is self-adjoint for
\begin{equation}\label{eq:KMS}
\ip A B_{\rho_\beta}=\Tr(\rho_\beta^{1/2}A^\dagger\rho_\beta^{1/2}B).
\end{equation}
We also permit the stated alternative convention: subtract a Hamiltonian derivation $i[F,\cdot]$ with $[F,H]=0$ before imposing symmetry. We call these the strict and commuting-drift conventions. An unrestricted coherent correction in a representation is not permission for an arbitrary final drift in the strict convention.

KMS symmetry implies resolved population detailed balance in every complete energy eigenbasis:
\begin{equation}\label{eq:population}
p_nW_{m,n}=p_mW_{n,m},\qquad
W_{m,n}=\sum_\alpha|\bra mJ_\alpha\ket n|^2,
\end{equation}
for $m\ne n$, including a resolution inside degenerate eigenspaces. Indeed the off-diagonal population matrix element of the commutator and each anticommutator vanishes. Aggregating populations over energy shells loses information and is not our hypothesis.

\begin{theorem}[Four-site scalarity]\label{thm:main}
Let $N\ge48$ be even, $t>0$, $V,\mu\in\R$, and $\beta>0$. For \eqref{eq:H}, every jump in any individually four-local representation \eqref{eq:GKSL} with KMS symmetry is scalar. In the strict convention $\mathcal L_*=0$. In the commuting-drift convention only that drift can remain.
\end{theorem}
No bath symmetry, Gaussian closure, simple spectrum, algebraic temperature, or vacuum-ground-state ordering is assumed. The conclusion is stronger than nonprimitivity. Table~\ref{tab:scope} separates the result from supporting ranges and weaker balance assumptions.

\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.20\textwidth}p{0.12\textwidth}p{0.17\textwidth}X@{}}
\toprule
Hamiltonian and support & Volume & Balance & Temperature and conclusion\\\midrule
Free XX, arbitrary $R$ & $N\ge12R$ & Resolved Slater population balance & Every $\beta>0$, $t\in\R\setminus\{0\}$, $\mu\in\R$: every jump scalar.\\
General diagonal $D$, arbitrary $R$ & $N\ge12R$ & Full KMS & Scalarity outside a finite possible exception set; also at positive algebraic $\beta$ for algebraic shifted sector matrices; explicit small-time interval in Appendix~\ref{app:range}.\\
General diagonal $D$, $R\le2$ & $N\ge24$ & Full KMS & Every $\beta>0$, no parity condition: every jump scalar.\\
Uniform XXZ, $R\le3$ & Even $N\ge36$ & Full KMS & Every $\beta>0$ and real $V,\mu$: every jump scalar.\\
Uniform XXZ, $R\le4$ & Even $N\ge48$ & Full KMS & Every $\beta>0$ and real $V,\mu$: Theorem~\ref{thm:main}.\\\bottomrule
\end{tabularx}
\caption{Scope of the scalarity results. In the interacting rows $t>0$, and $D$ is real occupation-diagonal and zero in sectors zero and one. A finite exception set bounds possible failure of selected witnesses, not necessarily failure of the full escape map. All physical rows retain analytical proofs.}\label{tab:scope}
\end{table*}

\section{From cluster escape to scalar noise}\label{sec:induction}
Write $H_q$ for the restriction to $q$ particles and $\Omega$ for the vacuum. For a fixed interval $S$, $P_{S,q}$ projects onto configurations with all $q$ particles in $S$. Let $W_{R,q}$ be the span of all configurations fitting in \emph{some} $R$-site interval, and $Q_{R,q}=I-P_{W_{R,q}}$. With $\tau=\beta/2$ define
\begin{equation}\label{eq:escape}
F_{S,q}(\tau)=Q_{R,q}e^{-\tau H_q}P_{S,q}.
\end{equation}
The domain is one interval; the excluded output space is a union of intervals. In particular $W_{R,1}$ is the full one-particle sector, so no one-particle escape theorem is available or needed.

\begin{proposition}[Escape criterion]\label{prop:criterion}
For the general diagonal-$D$ model, suppose $N\ge12R$ and every $F_{S,q}(\beta/2)$ is injective on $\ran P_{S,q}$ for $2\le q\le R$. Then KMS symmetry of an individually $R$-local representation implies scalarity of every jump.
\end{proposition}

The structural input is thermal reversal of the noise span, not support preservation of each reversed jump. With
\begin{equation}\label{eq:thermal}
\mathcal T(B)=e^{-\beta H/2}B^\dagger e^{\beta H/2},
\end{equation}
KMS symmetry gives $\mathcal T(J_\alpha)\in\spanop\{I,J_\gamma\}$. This follows from special GKSL representation theorems~\cite[Theorems 15 and 18]{FagnolaUmanita2010} or the CP/side-map decomposition~\cite{AmorimCarlen2021}~\cite[Lemma 9 and Theorem 10]{DingLiLin2025}. For clarity, subtract the full normalized trace of every jump. Choi projection orthogonal to vectorized identity removes every side-multiplication term and leaves the positive covariance of the centered jumps. Its range is intrinsic. Thermal adjunction preserves side maps and replaces the jumps by \eqref{eq:thermal}, establishing equality of the centered ranges even in a redundant representation. It does not preserve individual intervals.

The proof proceeds through the local occupation sectors. First the unchanged one-particle band $\mu-2t\cos k$ and a finite-grid zero count eliminate vacuum--one-particle transitions. In higher sectors, the KMS equation on the vacuum projector gives
\begin{equation}\label{eq:vacuum}
C_+=K_qC_-K_q,\quad K_q=e^{-\tau H_q},\quad
C_\pm=\sum_\alpha\ket{v_{\alpha,\pm}}\bra{v_{\alpha,\pm}},
\end{equation}
where $v_{\alpha,+}=P_qJ_\alpha\Omega$ and $v_{\alpha,-}=P_qJ_\alpha^\dagger\Omega$. The left side has no weight outside $W_{R,q}$. Taking its trace against $Q_{R,q}$ gives a sum of squared escapes, so injectivity kills each local vector. Every jump and its adjoint therefore has the vacuum as a reducing eigenvector.

Second, subtract that eigenvalue, $B_\alpha=J_\alpha-j_\alpha I$. Acting on $\Omega$ removes the scalar ambiguity in the reversed span: $\mathcal T(B_\alpha)\in\spanop\{B_\gamma\}$. Third, for $r\ge2$ the $r$--$1$ block of the reversed span gives
\begin{equation}\label{eq:onehigh}
0=Q_{R,r}K_r(B_\alpha^{1r})^\dagger K_1^{-1}.
\end{equation}
The right factor is invertible. Each column before $K_r$ is supported in the original interval, so escape kills $B_\alpha^{1r}$. Population balance reverses the zero rates and kills $B_\alpha^{r1}$. A separate Fourier argument eliminates the $1$--$1$ block.

Finally suppose all local rows and columns below occupation $q$ vanish. A global $q$-particle input with an outside spectator has fewer than $q$ particles locally and is annihilated. Every surviving $q\leftrightarrow r$ block has $q\le r\le R$ and all coordinates in the original interval. Reversal gives
\begin{equation}\label{eq:higher}
0=Q_{R,q}K_q(B_\alpha^{rq})^\dagger K_r^{-1}.
\end{equation}
Escape kills the block, including $r=q$; positive population-rate reversal kills the opposite block for $r>q$. At $q=R$ every local matrix entry is gone. Appendix~\ref{app:induction} supplies the Fourier count, gauge details, and positivity interfaces. Only positive $\tau$ is required in this conversion.

\section{Why four sites suffice}\label{sec:four}
The new geometric issue is the $q=3$ sector. There are four configurations inside $S=\{0,1,2,3\}$ but three complete translation orbits in $W=W_{4,3}$:
\begin{equation}\label{eq:orbits}
\begin{aligned}
A_x&=\ket{x,x+1,x+2},\qquad B_x=\ket{x,x+1,x+3},\\
C_x&=\ket{x,x+2,x+3}.
\end{aligned}
\end{equation}
The local domain is $\spanop\{A_0,A_1,B_0,C_0\}$, whereas $\dim W=3N$. A triple fits in four cyclic sites exactly when a clockwise gap is at least $N-3$. That long gap is unique at the stated sizes, proving the classification even for wrapping intervals.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{cluster_geometry.pdf}
\caption{Local domain and collective cluster space are different. Filled circles mark occupied sites. The dashed box is the fixed interval $S=\{0,1,2,3\}$; its four three-particle configurations belong to the three translation orbits $A,B,C$. The path $012\to013\to014\to015$ extends the rightmost particle and supplies the successive rows of the moment witness. The last two shapes lie outside every four-site interval.}\label{fig:geometry}
\end{figure}

\subsection{A classical no-return lemma}
\begin{lemma}[Affine exponential no-return]\label{lem:noreturn}
Let $A$ be finite Hermitian and $u,Au,A^2u,A^3u$ be linearly independent. Set $\mathcal K_2=\spanop_\C\{u,Au\}$. For every real $\tau\ne0$,
\begin{equation}\label{eq:noreturn}
v\in\mathcal K_2,\quad e^{-\tau A}v\in\mathcal K_2\quad\Longrightarrow\quad v=0.
\end{equation}
\end{lemma}
\begin{proof}
The spectral support of $u$ has at least four distinct real points; otherwise a polynomial of degree at most three annihilates $u$. Write $v=p(A)u$, $e^{-\tau A}v=q(A)u$ with affine $p,q$. At every supported $\lambda$, $p(\lambda)-e^{\tau\lambda}q(\lambda)=0$. For real coefficients the second derivative is
$-e^{\tau x}[\tau^2q(x)+2\tau q'(x)]$.
Unless $q=0$, its affine bracket has at most one zero, contradicting the two zeros forced by Rolle from four distinct original zeros. If the bracket vanishes identically, $\tau\ne0$ forces $q=0$ and then $p=0$. Apply the same argument to real and imaginary parts for complex coefficients.
\end{proof}
This is a degree-one specialization of the classical extended-Chebyshev property for real exponential polynomials~\cite{AldazKounchevRender2009}. Its physical use here requires the separate geometry and supported-spectrum argument. A one-dimensional variant also follows from the spectral theorem: a nonzero $u$ can satisfy $e^{-\tau A}u\in\C u$ at real $\tau\ne0$ only if it is an eigenvector of $A$.

\subsection{Two momenta and their reflection signs}
Put $h=H_3-3\mu I$ and
$A_k=N^{-1/2}\sum_xe^{ikx}A_x$, with analogous $B_k,C_k$. Physical translation has eigenvalue $e^{-ik}$, and reflection $J:x\mapsto-x$ acts as
\begin{equation}\label{eq:reflection}
\begin{aligned}
JA_k&=e^{-2ik}A_{-k},\\
JB_k&=e^{-3ik}C_{-k},\qquad JC_k=e^{-3ik}B_{-k}.
\end{aligned}
\end{equation}
At $k=0,\pi$ let $s=e^{ik}=\pm1$. Reflection stays within the momentum sector and
\begin{equation}\label{eq:parity}
W_k^+=\spanop\{A_k,B_k+sC_k\},\qquad
W_k^-=\C(B_k-sC_k).
\end{equation}
Thus the even combination at $\pi$ is $B_\pi-C_\pi$, not $B_\pi+C_\pi$.

For the outside shapes $F_x=\ket{x,x+1,x+4}$ and $G_x=\ket{x,x+3,x+4}$, direct hard-core spin hopping gives
\begin{equation}\label{eq:hopping}
\begin{aligned}
hA_k&=2VA_k-t(B_k+sC_k),\\
hU_k&=(V+st)U_k-t(F_k-G_k)/\sqrt2,
\end{aligned}
\end{equation}
where $U_k=(B_k-sC_k)/\sqrt2$. There is no fermionic reordering sign in this spin basis. The outside vectors are distinct orthonormal orbit vectors, so $U_k$ is not an eigenvector. Also $W_k^+=\spanop\{A_k,hA_k\}$.

\subsection{A moment witness}
Take normalized orbit rows of shapes $012,013,014,015$ and columns $A_k,hA_k,h^2A_k,h^3A_k$. Their overlap matrix is upper triangular with diagonal
\begin{equation}\label{eq:witness}
(1,-t,t^2,-t^3),\qquad \det=t^6.
\end{equation}
To see this, define a triple's cyclic span as $N-\max(\text{gaps})$. One hop increases it by at most one. From span two the successive displayed rows require at least zero, one, two, and three hops. At the first allowed order the path is unique and moves the rightmost particle from $2$ to $3$, $4$, and $5$. Other translates cannot contribute a shorter path, and a diagonal interaction insertion costs another order. Normalization of both orbit columns and rows cancels their $N$ factors. Consequently the full moment Gram satisfies
\begin{equation}\label{eq:moment}
\det\Gram(A_k,hA_k,h^2A_k,h^3A_k)\ge t^{12}.
\end{equation}
This is a moment determinant, not a selected heat-kernel minor. It has no temperature at which it could change sign.

\subsection{The full rectangular escape map}
By Lemma~\ref{lem:noreturn}, the even plane in each chosen momentum sector cannot return. By \eqref{eq:hopping} and the one-dimensional variant, neither can the odd line. Denote the least singular values of their complete three-column escape maps by $\delta_0,\delta_\pi>0$.

For an arbitrary complex local vector
$v=aA_0+bA_1+cB_0+dC_0$, where these subscripts now denote physical positions, its normalized momentum components obey
\begin{equation}\label{eq:twomomenta}
\begin{aligned}
v_{(0)}&=N^{-1/2}[(a+b)A_{k=0}+cB_{k=0}+dC_{k=0}],\\
v_{(\pi)}&=N^{-1/2}[(a-b)A_\pi+cB_\pi+dC_\pi],\\
\norm{v_{(0)}}^2+\norm{v_{(\pi)}}^2&=(2/N)\norm v^2.
\end{aligned}
\end{equation}
Translation of $S$ contributes only a common phase. Since momentum projections commute with $h$ and $P_W$, their escaped outputs are orthogonal. Therefore
\begin{equation}\label{eq:physicalbound}
\norm{Q_We^{-\tau h}v}^2\ge\frac2N\min(\delta_0,\delta_\pi)^2\norm v^2.
\end{equation}
This proves injectivity for every nonzero real $\tau$. Momentum zero alone misses $A_0-A_1$; the second momentum is essential. No symmetry of the jump family has entered.

\subsection{The other occupations and the conclusion}
For $q=2$, total-momentum reduction gives a relative-coordinate Jacobi path, with off-diagonal magnitude $2t|\cos(K/2)|$. At $K\ne\pi$, its positive-time heat kernel has nonzero minors from separations $1,2,3$ to $4,5,6$, by the classical additive-compound positivity argument~\cite{Schwarz1970}. The exceptional collective $\pi$ sector cannot contain a nonzero vector supported in one proper interval. For $q=4$, the local domain has one configuration, and strictly positive heat propagation on the connected hopping graph gives a nonzero outside component. Appendix~\ref{app:sectors} proves these statements with explicit bounds. Together with the $q=1$ Fourier argument and Proposition~\ref{prop:criterion}, they prove Theorem~\ref{thm:main}.

\section{Arbitrary support ranges}\label{sec:range}
\begin{theorem}[Free chain]\label{thm:free}
Let $D=0$, $N\ge12R$, $t\in\R\setminus\{0\}$, $\mu\in\R$, and $\beta>0$. Resolved population balance in the complete Slater energy eigenbasis forces every jump in an individually $R$-local representation to be scalar.
\end{theorem}
In the $q$-particle spin sector, the allowed momenta satisfy $e^{ikN}=(-1)^{q-1}$ and the energy is $\sum_j(\mu-2t\cos k_j)$. Varying one \emph{output} momentum on its own parity grid makes each local transition amplitude a degree-$(R-1)$ polynomial, up to a common phase. The sum of squared amplitudes is nonnegative. Population balance requires it to equal a Boltzmann exponential times another such polynomial at more grid points than the zero count allows. An induction over local occupations removes all remaining blocks. Appendix~\ref{app:free} includes the different input/output parity grids and the residual diagonal-block argument.

Firanko, Goldstein, and Arad already display the logarithmic loss/gain dispersion for Gaussian baths~\cite[Section 4.2]{FirankoGoldsteinArad2023}. The finite-grid argument and nonlinear spin-local induction are the extra steps here. Their general locality theorems concern detailed balance with $s\ne1/2$, stronger than isolated KMS symmetry, and are not restricted to Gaussian dynamics. We do not import those stronger assumptions into our interacting proof.

\begin{theorem}[Qualified interacting extension]\label{thm:general}
For general real diagonal $D$ vanishing in sectors zero and one, $t>0$, and $N\ge12R$, individually $R$-local KMS jumps are scalar under any of the following sufficient conditions:
\begin{enumerate}
\item At fixed finite $H,N,R$, $\beta>0$ avoids a finite possible exceptional set.
\item The shifted matrices $H_q-q\mu I$, $2\le q\le R$, have algebraic entries and $\beta>0$ is algebraic.
\item $0<\beta\le\beta_0$ for the explicit norm-controlled threshold in Appendix~\ref{app:range}.
\end{enumerate}
\end{theorem}
The proof selects escaping rows by shifting the leftmost particle. Unique shortest paths produce factorial blocks with a nonzero determinant. The heat minor is therefore a nonzero finite exponential polynomial. Rolle counting gives finitely many real zeros, and Lindemann--Weierstrass excludes nonzero algebraic times in the arithmetic case~\cite{Eberl2021}. The chemical-potential shift contributes only a nonzero scalar, so $\mu$ remains arbitrary real. The relevant determinant algebra is classical; related factorial-Hankel inversion is discussed by Habermann~\cite{Habermann2018}. Neither density of algebraic temperatures nor positivity of heat-kernel entries removes all possible real zeros.

\section{An intrinsic all-noise defect}\label{sec:quant}
Scalarity excludes all noise, including jumps annihilating the vacuum. A quantitative statement must therefore measure more than vacuum transitions. For trace-centered local jumps $B_\alpha$, define
\begin{equation}\label{eq:activity}
a=\sum_\alpha2^{-R}\Tr_S(B_\alpha^\dagger B_\alpha).
\end{equation}
Shorter supports are padded with identities. This normalized quantity equals the full-space trace-centered activity and is representation invariant: it is the trace of the full projected Choi covariance divided by $2^N$, or the initial entanglement-infidelity rate for a maximally entangled input. The quantitative bounds allow arbitrary individually local generators, without KMS symmetry. Under exact KMS, Theorem~\ref{thm:main} instead forces $a=0$.

Retain all occupations zero through $R$, with
\begin{equation}\label{eq:cutoff}
\begin{gathered}
P=\sum_{q=0}^RP_q,\qquad M=\sum_{q=0}^R\binom Nq,\qquad K=e^{-\tau PHP},\\
u(B)=PBP-\frac{\Tr(PBP)}M I.
\end{gathered}
\end{equation}
Then $\norm{u(B)}_\HS^2\ge2^R a(B)$, because configurations wholly inside $S$ contain a full copy of its local Hilbert space. The occupation projector $\prod_{x\in S}n_x$ has activity $2^{-R}(1-2^{-R})$ yet zero centered visibility below cutoff $R$. A vacuum-only defect cannot control it.

Physical compression includes leakage. In $\ell(X)=P\mathcal L_*(PXP)P$, the anticommutator uses $PJ^\dagger JP$, which differs from $(PJP)^\dagger(PJP)$ by $PJ^\dagger(I-P)JP\ge0$. Let $\Pi=I-\vket I\vbra I/M$, and let $J_M$ denote unnormalized Choi vectorization. Side maps, including coherent and leakage terms, vanish after two-sided $\Pi$ projection. With $\ell^\sharp=\Gamma\ell^\dagger\Gamma^{-1}$ and $\Gamma(X)=KXK$,
\begin{equation}\label{eq:Delta}
\begin{aligned}
\Delta&=\Pi J_M(\ell-\ell^\sharp)\Pi\\
&=\sum_\alpha\bigl(\vket{u_\alpha}\vbra{u_\alpha}
 -\vket{\mathcal T u_\alpha}\vbra{\mathcal T u_\alpha}\bigr),
\end{aligned}
\end{equation}
where $u_\alpha=u(B_\alpha)$ and $\mathcal T u=Ku^\dagger K^{-1}$.

Use plain traceless Hermitian Pauli strings $P_a$, with $2^{-R}\Tr_S(P_aP_b)=\delta_{ab}$. Write $B_\alpha=\sum_a z_{\alpha a}P_a$ and, assigning each channel to a containing interval, set $c_S=\sum_{\alpha\in S}z_\alpha z_\alpha^\dagger$. A single nonidentity Pauli has activity one. Choi vectorization and cutoff Hilbert--Schmidt norms remain unnormalized. If $U_S$ collects the centered compressed Pauli vectors and $W_S$ their thermal reversals, then
\begin{equation}\label{eq:cone}
\Delta(c)=\sum_S(U_Sc_SU_S^\dagger-W_Sc_S^\top W_S^\dagger),
\quad c_S\succeq0,\quad a=\sum_S\Tr c_S.
\end{equation}
The transpose is necessary because thermal reversal is antilinear. There is one PSD block per interval. Arbitrary cross-interval covariance would include collective $Q$ and change the theorem. Trace normalization and PSD dual witnesses have direct precedent~\cite[Section IV]{TupkaryEtAl2024}~\cite[Eqs.~(34)--(39)]{SarmaEtAl2026}. Sarma et al. also bound stationary-state trace distance in their weak-coupling setting~\cite[Lemma 1]{SarmaEtAl2026}; our bounds concern generators and processes.

Define
\begin{equation}\label{eq:zeta}
\zeta=\min_{c_S\succeq0,\ \sum_S\Tr c_S=1}\norm{\Delta(c)}_1.
\end{equation}
The cone section is compact. If $\Delta=0$, the corresponding CP map admits a KMS trace-preserving coherent completion~\cite{AmorimCarlen2021}~\cite[Theorem 10]{DingLiLin2025}. Transfer of the complete occupation proof to the retained sectors forces $a=0$, a contradiction. This completion is an auxiliary generator, not the physical leaky compression. Thus $\zeta>0$ at every parameter point covered by the scalarity and escape arguments.

\begin{theorem}[Explicit four-site lower certificates]\label{thm:quant}
Fix a compact parameter box
\begin{equation}\label{eq:box}
0<t_-\le t\le t_+,\quad |V|\le v,\quad |\mu|\le u,\quad
0<\tau_-\le\beta/2\le\tau_+.
\end{equation}
For even $N\ge48$, the explicit positive recurrence in Appendix~\ref{app:quant} gives $C_4=C_4(N;\mathrm{box})>0$ such that
\begin{equation}\label{eq:quantmain}
\zeta\ge\frac{16}{MC_4}=\Omega_{\rm box}(N^{-20}).
\end{equation}
For every individually four-local generator with $a>0$, without assuming KMS symmetry,
\begin{equation}\label{eq:process}
\begin{aligned}
\frac{\norm{\ell-\ell^\sharp}_\diamond}{a}&\ge\frac{16}{M^2C_4},\\
\inf_{\mathcal K_*}\frac{\norm{\mathcal L_*-\mathcal K_*}_\diamond}{a}
&\ge\frac{16}{M^2C_4(1+\kappa)},
\end{aligned}
\end{equation}
where the infimum is over exact KMS comparison generators for the same target and convention, and $\kappa=\exp[\beta\,\mathrm{width}(PHP)]$ is bounded on the box. Both lower certificates are $\Omega_{\rm box}(N^{-24})$.
\end{theorem}
These are lower-bound certificates, not optimal scaling laws. At $N=48,t=1,V=2,\mu=0,\beta=0.2$, the expression in \eqref{eq:quantmain} is approximately $1.2540\times10^{-190}$. The formula is rigorous; this decimal is not a certified rounded endpoint. A positive finite-volume obstruction can be numerically negligible.

\begin{proposition}[Separate exact two-site certificate]\label{prop:cert}
At $N=24,R=2,t=1,V=2,\mu=0,\beta=1/5$, $M=301$, an integer/rational dual certificate gives the following bounds. Both quotients hold for every individually two-local generator with $a>0$, without assuming KMS symmetry:
\begin{equation}\label{eq:cert}
\begin{aligned}
\zeta&\ge\frac7{900},\qquad
\frac{\norm{\ell-\ell^\sharp}_\diamond}{a}\ge\frac7{270900},\\
\inf_{\mathcal K_*}\frac{\norm{\mathcal L_*-\mathcal K_*}_\diamond}{a}
&\ge\frac7{1625400}.
\end{aligned}
\end{equation}
\end{proposition}
The witness covers all 15 traceless two-spin directions and all 24 cyclic intervals. Its translation symmetry is a property of the witness, not of the bath. Appendix~\ref{app:certificate} records the degree-40 fixed-point heat enclosure, rational positivity checks, independent arithmetic route, and software trust base.

\boundary Proposition~\ref{prop:cert} is ordinary exact computer-assisted mathematics, not a Lean theorem or a four-site certificate. Equations~\eqref{eq:quantmain}--\eqref{eq:cert} concern generator/covariance defects per activity, not stationary-state error, finite-time channel error, entropy production, relaxation rate, or preparation cost.

\section{Conditioning and verification scope}\label{sec:verification}
A qualitative no-return result does not by itself give uniform conditioning. For the abstract map $(I-P_{\mathcal K_2})e^{-\tau A}|_{\mathcal K_2}$, the input Gram metric matters. Its least singular value has the fixed-matrix law $(b_1b_2b_3/12)|\tau|^3+O(|\tau|^4)$ for positive first three Lanczos coefficients. The full physical four-column map is different. Proposition~\ref{prop:physicaljet} proves $\sigma_{\min}=\sqrt{3/8}\,t^2|\tau|^2+O(|\tau|^3)$ for every $N\ge8$, every interval, and arbitrary real occupation-diagonal interactions. The proof enumerates all relevant spin-hopping paths and supplies a norm-controlled small-time lower bound. Appendix~\ref{app:conditioning} keeps this physical result separate from the abstract cubic law and from covariance-gap exponents.

The 46 inherited formal declarations, recompiled in the present joined audit, cover exponential-affine no-return and represented finite-dimensional consequences. A standard-exponential bridge proves the needed coordinate identity from continuous left eigenfunctionals rather than assuming exponential compatibility. Appendix~\ref{app:formal} records the statement families, dependency pins and controls.

Four modules formalize $N=48$ occupation hopping, arbitrary real diagonal energies, and projection outside every four-site interval. For $S=\{0,1,2,3\}$, kernel-checked paths derive the four first jets and two kernel second jets in \eqref{eq:physicaljets}, then their Gram and positivity identities in \eqref{eq:physicalgram}--\eqref{eq:physicalresidual}. The same maps on the complete finite real coordinate space give the convergent standard exponential series, with its first two coefficients proved equal to the physical jets. This join uses the finite coordinate topology; the Gram form is verified separately. Translation covariance, complex Hilbert singular asymptotics and remainder bounds are not formalized.

More precisely, for a bounded operator $A$ on a complete complex normed space, four continuous linear functionals $\phi_j$ are supplied with distinct real $\lambda_j$ and
\begin{equation}\label{eq:formal}
\phi_j(Aw)=\lambda_j\phi_j(w),\qquad \phi_j(u)\ne0.
\end{equation}
Continuous evaluation of the convergent exponential series proves \eqref{eq:noreturn} for the actual $\exp(-\tau A)$; compatibility is derived, not assumed.

\boundary Existence of the four supported eigenfunctionals for a general Hermitian operator, their extraction from Krylov independence, the all-volume physical geometry, analytical singular-value and remainder estimates, the KMS occupation induction, covariance constants, norm conversions, and $7/900$ remain outside this formal acceptance. The finite $N=48$ hopping jets, their standard-exponential coefficient identification, and their real Gram identities are explicit physical exceptions, not a formal proof of the scalarity theorem or a tensor-spin-algebra reconstruction. The accepted axiom closures use only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no custom axiom or placeholder occurs in accepted source. Counts describe coverage, not confidence scores.

\section{Discussion}\label{sec:discussion}
The obstruction requires exact target, support, and reversibility. Fixed-point and modular-closure theories~\cite{JohnsonTicozziViola2016} additionally assume common-fixed-point structure for local terms; quantum Markov-network results~\cite{BrownPoulin2012} assume exact conditional independence. Neither follows from global KMS symmetry and individual jump locality, so these theories do not supply a general noncommutative shortcut.

Extended lead modes and weak-coupling or large-lead limits~\cite{ReichentalEtAl2018} do not give an exact finite-parameter counterexample on the closed ring. A local channel's generated parent Hamiltonian~\cite{AradFirankoGurevich2025} need not be the prescribed XXZ target. Thermodynamic-cost and conditional-correlation examples~\cite{Gopalakrishnan2026,NegariZouHsieh2026} distinguish locality, correlations, entropy, and mixing. Finite-range topological preparation obstructions have an established analytic-polynomial mechanism~\cite{Goldstein2019}.

Open questions for all positive temperatures include removing evenness or uniformity, proving all-temperature rectangular escape at larger supports, and avoiding all-entry recurrence losses through a cone-specific argument. A selected-minor zero, finite scan, or small numerical defect settles none. A stationarity-only theorem needs a different mechanism: stationarity does not supply thermal-span closure.

\section{Research method and contributions}\label{sec:methods}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst-driven workflow, developed controls, and supervised criticism, repair, formalization, and manuscript preparation. Semantic scenarios prompted hypotheses about local contacts and collective spectral response; they supplied neither proof evidence nor a demonstrated methodological advantage.

OpenAI models contributed to ideation, derivations, code, literature comparison, criticism, formalization, and writing. Reviews and controls were internal AI-assisted checks, not external human peer review. Analytical results outside the formal scope lack external mathematical validation. Analytical derivations, exact finite computations, floating diagnostics, and kernel-accepted statements remain distinct.

\section*{Acknowledgments and availability}
The author thanks the cited researchers and Lean/mathlib contributors, without implying participation or endorsement. EQP AI supported the prototype.

Editable sources, evidence maps and build receipts accompany the manuscript. Some historical dependencies are omitted; no clean-machine reproduction or public deposition is claimed. Third-party manuscripts are not redistributed.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Resolved balance and complete occupation induction}\label{app:induction}
This appendix supplies the interfaces in Proposition~\ref{prop:criterion}. Write $B^{rq}=P_rBP_q$, so the first index is the output occupation. All traces and covariance norms are finite dimensional. Gibbs weights are strictly positive at every finite $\beta$; a vacuum-ground-state condition is never used.

\subsection{The rate-polynomial zero count}
\begin{lemma}\label{lem:rates}
Let $A,B$ be nonnegative real trigonometric polynomials of degree at most $d$, and let $a\ne0$, $c\in\R$. Unless $A=B=0$, the equation $A(k)=e^{c+a\cos k}B(k)$ has at most $10d+3$ distinct solutions on the circle.
\end{lemma}
\begin{proof}
If one polynomial is identically zero, the other's at most $2d$ zeros suffice. Otherwise the union of their zero sets has at most $4d$ points, and their common zero set at most $2d$. On every complementary arc both are positive. Set $f=\log A-\log B-c-a\cos k$. The numerator of $f'$ is
\begin{equation}
T=A'B-AB'+a\sin(k)AB,
\end{equation}
a trigonometric polynomial of degree at most $2d+1$. It is not identically zero. If it were, $A/B$ would agree on an arc with a constant multiple of $e^{a\cos k}$. Analytic continuation in $z=e^{ik}$ would identify a rational Laurent function with $e^{a(z+z^{-1})/2}$, which has essential singularities at zero and infinity. Thus $T$ has at most $4d+2$ zeros. Rolle counting on at most $\max(1,4d)$ positive arcs, followed by addition of common zeros, gives the stated conservative bound. The same expression covers $d=0$ and the circle's coordinate cut.
\end{proof}

A local vacuum-to-one-particle amplitude is a polynomial in $e^{\pm ik}$ with exponents in $0,\ldots,R-1$, up to an interval-translation phase. Its squared modulus, summed over channels, is a nonnegative degree-$(R-1)$ trigonometric polynomial. Wrapping an interval only changes the phase on the physical momentum grid. The balance ratio is $e^{-\beta\mu+2\beta t\cos k}$. Since $N\ge12R>10(R-1)+3$, Lemma~\ref{lem:rates} forces both rate polynomials to vanish. Nonnegative summands then force every individual transition amplitude to vanish.

After subtracting the local vacuum entry of a jump, its one-to-one block has both rows and columns in its interval, even before any higher block is removed. A spectator outside would leave the local vacuum unchanged, and that entry is zero. Fix an input momentum $k'$, vary the output $k$, and apply the same polynomial argument to the two rates. There are $N-1$ off-diagonal states, enough for the zero count. The surviving block is diagonal in plane waves and therefore commutes with translation. A matrix supported in both indices on one proper interval cannot be nonzero and translation invariant: translating any nonzero row configuration until a particle leaves the interval contradicts that support. Thus the full one-to-one block vanishes, including its momentum diagonal.

\subsection{Noise span and scalar gauges}
For any representation, subtract the full normalized trace, $\widehat J_\alpha=J_\alpha-2^{-N}\Tr(J_\alpha)I$. With unnormalized Choi vectorization, projection orthogonal to $\vket I$ removes terms $AX$ and $XB$ and leaves $\sum_\alpha\vket{\widehat J_\alpha}\vbra{\widehat J_\alpha}$. The range of a positive sum of rank-one matrices is the span of its defining vectors. Consequently that span is independent of redundant channel choices and scalar gauges. Thermal adjunction sends side maps to side maps and centered jumps to centered reversed jumps, since $\Tr\mathcal T(B)=\overline{\Tr B}$. Equality of the generators, also after subtraction of a permitted drift, gives
\begin{equation}
\mathcal T(J_\alpha)\in\spanop\{I,J_\gamma\}.
\end{equation}
This is the finite-dimensional range version of the structural results cited in Section~\ref{sec:induction}.

For $q\ge2$, the $q$--$q$ output block of the vacuum input has no coherent or anticommutator contribution. KMS symmetry therefore gives \eqref{eq:vacuum}. Since $C_+$ has support in $W_{R,q}$,
\begin{equation}
0=\Tr(Q_{R,q}C_+)=\sum_\alpha\norm{Q_{R,q}K_qP_qJ_\alpha^\dagger\Omega}^2.
\end{equation}
Each vector before $K_q$ is supported in its own interval. Positive-time injectivity kills all of them, then $C_+=0$. No vacuum transition to occupation above $R$ is local. Together with the one-particle argument, this makes $J_\alpha\Omega=j_\alpha\Omega$ and $J_\alpha^\dagger\Omega=\overline{j_\alpha}\Omega$. The scalar-shifted $B_\alpha=J_\alpha-j_\alpha I$ and their adjoints kill the vacuum. Applying the span relation to $\Omega$ removes its possible identity term.

\subsection{The cross-sector and diagonal interfaces}
For $r\ge2$, every vector in the $r$--$1$ block of $\spanop\{B_\gamma\}$ has $r$-sector rows in $W_{R,r}$. Indeed, a nonzero one-particle action must have its particle in the jump's interval; the local vacuum column is zero. Equation~\eqref{eq:onehigh} follows. Cancelling $K_1^{-1}$ and applying escape column by column kills $B_\alpha^{1r}$.

The reverse implication is a statement about total rates, not individual channel balance. If $P_qB_\alpha P_r=0$ for all $\alpha$, each summed transition rate between a sector-$r$ and a sector-$q$ energy eigenvector vanishes. Resolved balance and positive Gibbs weights make the reverse sum vanish. Every squared modulus in it is nonnegative, so each reverse amplitude vanishes separately. This reasoning remains valid when the two energies are degenerate, because the eigenvectors in different number sectors are distinct. It kills $B_\alpha^{r1}$. The preceding one-to-one argument finishes occupation one.

Now suppose all local rows and columns below $q$ are zero. An outside spectator on a global $q$-particle side leaves fewer than $q$ particles in the interval and forces the matrix element to vanish. Every surviving block adjacent to sector $q$ therefore has both configurations wholly inside the original interval, and its other occupation lies between $q$ and $R$. The common row support of the reversed span gives \eqref{eq:higher}. The factor $K_r^{-1}$ is invertible, and the adjoint block has individual-interval-supported columns, so escape kills $B_\alpha^{rq}$. For $r=q$ this directly kills the diagonal occupation block. For $r>q$ the rate argument kills its reverse. Induction through $q=R$ proves $B_\alpha=0$ as a full local matrix.

Scalar dissipators vanish identically. Since KMS symmetry implies stationarity, the remaining coherent generator commutes with the faithful Gibbs state and hence with $H$. Such a commuting derivation is skew-adjoint for the KMS inner product; strict self-adjointness makes it zero. In the explicitly permitted drift convention it remains.

\section{The free theorem with arbitrary range}\label{app:free}
For $D=0$, the $q$-particle spin eigenfunctions are Slater determinants on ordered coordinates, with momenta on the grid $e^{ikN}=(-1)^{q-1}$. Their energies are sums of $\epsilon(k)=\mu-2t\cos k$. These grids encode the periodic spin boundary condition. The local jumps themselves are arbitrary spin matrices; replacing their support by fermionic CAR locality is not part of the proof.

Fix $q\le R$ and all but one momentum of a $q$-particle eigenstate. A vacuum amplitude is a finite sum over configurations inside one interval. Expansion of its determinant in the varied momentum makes it a polynomial in $e^{\pm ik}$ with exponents $0,\ldots,R-1$, up to a phase. Both forward and reverse rates have the same degree bound. There are $N-q+1$ allowed varied momenta after collisions are excluded. Population balance gives $A(k)=e^{c+2\beta t\cos k}B(k)$. Since $N-q+1>10(R-1)+3$, Lemma~\ref{lem:rates} kills every vacuum transition in both directions. Subtract the resulting scalar vacuum eigenvalues.

Assume local rows and columns below occupation $q$ have vanished. As in Appendix~\ref{app:induction}, both sides of a nonzero block adjacent to global sector $q$ must lie wholly inside one interval. Fix a $q$-particle input eigenstate $\ket K$ and an output sector $q\le r\le R$. Vary only the first output momentum $p_1$ on the \emph{$r$-sector} grid, holding $p_2,\ldots,p_r$ fixed. The input wavefunction contributes coefficients; it is not varied and need not use the same parity grid. Both rates still have degree at most $R-1$ and satisfy
\begin{equation}
W_{P,K}=e^{-\beta(E(P)-E(K))}W_{K,P}.
\end{equation}
At least $N-r$ nodes remain after collisions and, if $r=q$, the possible identical eigenstate are excluded. This exceeds the zero count. Every off-diagonal eigenstate transition vanishes separately. The remaining $q$--$q$ block is diagonal in the complete Slater basis, including degenerate energies, and so commutes with physical translation. Its individual-interval support forces it to vanish by the translate-out argument. This completes the induction and proves Theorem~\ref{thm:free}.

No stationarity premise is needed for the scalar-jump conclusion itself: population rates do not constrain a coherent $G$. If stationarity is imposed afterward, $[G,H]=0$ follows. At $t=0$ or $\beta=0$ the dispersive exponential disappears and local thermal or depolarizing controls are possible. Thus neither limit can be silently included. The factor 12 is a convenient sufficient threshold, not an optimum.

\section{Compact witnesses at general interacting range}\label{app:range}
Fix $2\le q\le R$, set $h=R-q+1$ and $d=\binom Rq$, and rotate $S$ to $\{0,\ldots,R-1\}$. Write an input configuration as $X=(a,Z)$, where $Z=(x_2,\ldots,x_q)$ and $0\le a<x_2$. Select the output $Y_X=(a-h,Z)$, reducing signed coordinates modulo $N$ for the physical ket. This row is outside $W_{R,q}$ when $N\ge4R$: its occupied signed span is between $R$ and $2R-2$, so neither its complementary cyclic gap nor an internal gap is large enough for containment in an $R$-site interval. The selected rows are distinct.

For another input $X'=(b,Z')$, the shortest hopping distance to $Y_X$ is
\begin{equation}\label{eq:distance}
\ell=h+b-a+\sum_{i=2}^q|x'_i-x_i|.
\end{equation}
All source and target coordinates share a signed arc of length at most $2R-2<N/2$, so every pairwise source--target displacement is shorter than a winding alternative. The absolute-distance Monge inequality makes ordered matching minimal. Ordered transport is realizable by moving left-going particles in increasing order and right-going particles in decreasing order, without collisions. If $Z=Z'$, the unique shortest path moves only the leftmost particle. Otherwise at least one extra hop is needed. A diagonal interaction insertion cannot contribute at the first permitted order.

Let $A_q=H_q-q\mu I$ and let $M_q(\tau)$ be the selected $d\times d$ heat submatrix. Divide its row $X$ by $(t\tau)^{h-a}$ and its column $X'$ by $(t\tau)^b$. The normalized matrix $C(\tau)$ has a removable singularity at zero and
\begin{equation}\label{eq:factorial}
C(0)_{(a,Z),(b,Z')}=\frac{\delta_{Z,Z'}}{(h+b-a)!}.
\end{equation}
For a fixed tail $Z$, its block has $a,b=0,\ldots,m-1$, $m=\min Z\le h$. Multiplying column $b$ by $(h+b)!$ produces monic falling-factorial polynomials in $h+b$, of degrees $a$. Vandermonde evaluation gives
\begin{equation}\label{eq:factdet}
\det T_{h,m}=\prod_{j=0}^{m-1}\frac{j!}{(h+j)!}>0.
\end{equation}
Thus, with $c_{R,q}$ the product of these block determinants,
\begin{equation}\label{eq:heatminor}
\det M_q(\tau)=(t\tau)^{dh}\bigl(c_{R,q}+O(\tau)\bigr),\qquad c_{R,q}>0.
\end{equation}
This determinant exponent is not a least-singular-value exponent.

Finite Hermitian spectral decomposition and Cauchy--Binet express \eqref{eq:heatminor} as a finite sum of real exponentials. Combine equal exponent sums first. The leading coefficient proves the remaining exponential polynomial is nonzero. A sum of $m$ exponentials with distinct real exponents has at most $m-1$ distinct real zeros: divide by one exponential, differentiate, and use Rolle induction. Each selected minor therefore has finitely many zeros. Union over finitely many sectors and intervals gives the exception set in Theorem~\ref{thm:general}; full-map rank failure is a subset, not necessarily the whole set.

If $A_q$ has algebraic entries, its distinct eigenvalues are algebraic, and each spectral projector is an algebraic polynomial in $A_q$ using the distinct eigenvalues. Degeneracy causes no problem. Hence the grouped coefficients and exponent sums are algebraic. At nonzero algebraic $\tau$, distinct exponent sums give distinct algebraic arguments of the exponential. The classical Lindemann--Weierstrass theorem in its linear-independence form then excludes a zero. The exact formulation is stated in the checked account by Eberl~\cite{Eberl2021}. This is an invocation of a classical theorem, not a C164 formalization of its proof. Restoring the factor $e^{-q\mu\tau}$ changes no rank and imposes no arithmetic condition on $\mu$.

For an explicit real small-time interval, suppose $\norm{A_q}_\op\le B_q$ uniformly in volume and put
\begin{equation}\label{eq:smalltime}
\begin{aligned}
s_0&=\left(\sum_{i,j}|(C(0)^{-1})_{ij}|\right)^{-1},\\
\mathcal M_q&=\max_{1\le\ell\le2h-1}\frac{B_q^{\ell+1}}{t^\ell(\ell+1)!},\\
\tau_{0,q}&=\min\left\{B_q^{-1},t^{-1},\frac{s_0}{6d\mathcal M_q}\right\}.
\end{aligned}
\end{equation}
The normalized entry remainder is bounded by
$|\tau|e^{B_q|\tau|}B_q^{\ell+1}/[t^\ell(\ell+1)!]$ at its first allowed order $\ell=h+b-a$. Thus $\norm{C(\tau)-C(0)}_\op\le3d\mathcal M_q|\tau|\le s_0/2$ for $0<|\tau|\le\tau_{0,q}$. The inverse-entry sum bounds the inverse spectral norm. Restoring row and column scaling gives
\begin{equation}\label{eq:smallbound}
\sigma_{\min}(F_{S,q}(\tau))\ge e^{-q\mu\tau}\frac{s_0}{2}|t\tau|^{2h-1}.
\end{equation}
Set $\beta_0=2\min_{q=2}^R\tau_{0,q}$. For nearest-neighbor interactions with $|V_x|\le v$, the fixed-sector estimate $B_q=q(2t+v)$ suffices. General $D$ uses its actual sector norm. For $R=1$ no higher-sector threshold is required.

\boundary These arguments do not show escape for every nonzero real thermal parameter $\tau$ at arbitrary range. Nonzero values on dense algebraic times do not exclude isolated real zeros. A sign change of a selected heat minor also does not establish a kernel of the complete rectangular map or construct a positive KMS bath.

\section{The remaining sectors and explicit physical constants}\label{app:sectors}
For even $N$, take total momentum $K=2\pi m/N$ and normalized relative states
\begin{equation}
\ket{r,K}=N^{-1/2}\sum_x e^{iK(x+r/2)}\ket{x,x+r},\qquad r<N/2.
\end{equation}
The endpoint $r=N/2$ exists only for even $m$ and has its own normalization. After removal of $2\mu$, the relative-coordinate matrix has diagonal $V$ at $r=1$, zero elsewhere, off-diagonal $-2t\cos(K/2)$, and a final $\sqrt2$ factor when the endpoint exists. For $K\ne\pi$, a sign gauge makes it an irreducible Jacobi matrix with negative off-diagonals. Its additive compounds on ordered subsets have Metzler generators, and their heat matrices are strictly positive. This proves the required minors are nonzero, the classical mechanism of totally positive differential systems~\cite{Schwarz1970}. It is a path statement, not total positivity on the full many-particle ring graph.

For $R=4$, the columns $1,2,3$ and rows $4,5,6$ exist at every declared volume. A returning local pair vector has initial and final support only at separations at most three, so the invertible minor kills each $K\ne\pi$ component. A residual vector at $K=\pi$ would be a translation eigenvector supported in a proper interval, impossible by translation of a nonzero configuration. This also proves the corresponding $R=3$ case. At $R=2$ the pair domain is already one-dimensional, and entrywise positive heat propagation suffices even for nonuniform real diagonal $D$ and without evenness.

For the quantitative four-site bound choose $m=\lfloor N/6\rfloor$, $\theta=2\pi m/N$, so $\pi/4\le\theta\le\pi/3$, and use $K=0,\pm\theta$. Put $B_2=4t_++2v$. On the third compound, one length-nine path takes $\{1,2,3\}$ to $\{4,5,6\}$ by moving the rightmost coordinate first. Each edge has weight at least $t_-$, and the diagonal is bounded below by $-3v$. Hence the heat minor determinant is at least
\begin{equation}
e^{-3v\tau_+}(\tau_-t_-)^9/9!.
\end{equation}
Its other two singular values are at most $e^{\tau_+B_2}$ each. The three-momentum evaluation matrix with columns $1,z,z^2$ has determinant magnitude
$8\sin^2(\theta/2)\sin\theta>1/2$ and squared Frobenius norm $9$, giving a conservative least singular value $1/18$. Padding shorter separation-polynomials by zero yields
\begin{equation}\label{eq:c2}
s_2=\frac{c_2}{\sqrt N},\qquad
c_2=\frac{(\tau_-t_-)^9e^{-\tau_+(3v+2B_2+2u)}}{18\cdot9!}.
\end{equation}

For $q=3$, $B_3=6t_++3v$ bounds the chemical-potential-free sector norm. Equation~\eqref{eq:hopping} gives $\det G_2=2t^2$ for the first two normalized Krylov columns, and \eqref{eq:moment} gives $\det G_4\ge t^{12}$. Appendix~\ref{app:conditioning}'s normalized bound gives the even-plane constants
\begin{equation}\label{eq:c3}
\begin{gathered}
r=\tau_+B_3,\qquad
 d_S=\frac{\tau_-^4t_-^4e^{-4r}}{24\sinh r},\qquad
 d_C=\frac{\tau_-^3t_-^4e^{-5r}}{24B_3},\\
 d_O=\tau_-t_-e^{-r},\qquad
 c_3=e^{-3u\tau_+}\sqrt2\max(d_S,d_C),\qquad s_3=c_3/\sqrt N.
\end{gathered}
\end{equation}
For the odd line, the spectral variance is $t^2$ by \eqref{eq:hopping}. The double-integral variance identity and the scalar lower Lipschitz bound $|e^{-\tau x}-e^{-\tau y}|\ge\tau e^{-\tau B_3}|x-y|$ on $[-B_3,B_3]$ give the $d_O$ bound. The even bound is always smaller: using $\tau_-t_-\le r/6$ and $t_-/B_3\le1/6$,
\begin{equation}
\frac{d_S}{d_O}\le\frac{r^2e^{-3r}}{5184}<1,
\qquad
\frac{d_C}{d_O}\le\frac{r^2e^{-4r}}{5184}<1.
\end{equation}
Thus no extra odd minimum is necessary in \eqref{eq:c3}. The two orthogonal momentum sectors supply the factor $\sqrt{2/N}$; no additional $N$ factor belongs in the moment determinants.

For $q=4$, the local input is $\ket{0,1,2,3}$. The outside configuration $\ket{-1,1,2,3}$ is one hop away and does not fit in any four-site interval. If $h_4=H_4-4\mu I$, then $-h_4+4vI$ is entrywise nonnegative. Retaining its first-order exponential term yields
\begin{equation}\label{eq:c4}
s_4=c_4=\tau_-t_-e^{-4\tau_+(v+u)}.
\end{equation}
This is a one-column estimate. It does not assert positivity of higher-rank minors on a general configuration graph.

\section{All-noise covariance and the explicit recurrence}\label{app:quant}
\subsection{Visibility and physical compression}
For a full trace-centered local $B$, the configurations wholly inside its interval form a copy of the local $2^R$-dimensional Hilbert space within the cutoff. For every scalar $z$,
\begin{equation}
\norm{PBP-zI}_\HS^2\ge\norm{B_S-zI_S}_\HS^2.
\end{equation}
Minimizing over $z$ proves $\norm{u(B)}_\HS^2\ge2^Ra(B)$. The complementary bound $\norm{u(B)}_\HS^2\le M\norm B_\op^2\le M2^Ra(B)$ is sometimes useful. At cutoff $R-1$, a full-occupancy projector compresses to zero; its centered version compresses to a scalar and disappears under $u$. Its positive full activity proves that all occupations through $R$ are necessary for this general visibility argument.

Write $J_c=PJP$, $A_c=PJ^\dagger JP$, and $G_c=PGP$. The actual compression is
\begin{equation}
\ell(X)=-i[G_c,X]+\sum_\alpha\left(J_{c,\alpha}XJ_{c,\alpha}^\dagger-\tfrac12\{A_{c,\alpha},X\}\right).
\end{equation}
Its leakage $A_c-J_c^\dagger J_c=PJ^\dagger(I-P)JP$ may be nonzero. Choi matrices of side maps have $\vket I$ on one side, so $\Pi$ kills them before and after thermal adjunction. Centering commutes with thermal reversal because trace is conjugated. These facts prove \eqref{eq:Delta} without treating the compression as trace preserving.

For $\Delta=0$, the CP map $\Psi(X)=\sum_\alpha u_\alpha Xu_\alpha^\dagger$ is KMS symmetric. Set $A=\sum_\alpha u_\alpha^\dagger u_\alpha$. In an eigenbasis of positive $K$ define
\begin{equation}\label{eq:completion}
G_{ij}=-\frac{i}{2}\frac{k_i-k_j}{k_i+k_j}A_{ij}.
\end{equation}
This is Hermitian and solves $i(GK+KG)=(KA-AK)/2$. Then $\Psi-\{A,\cdot\}/2-i[G,\cdot]$ is trace preserving and KMS symmetric. Its jumps are precisely the compressed local matrices plus scalar gauges. The occupation argument transfers block by block because it uses no global occupation above $R$; it does not require treating the cutoff as a tensor product. This proves the zero-defect implication needed for compactness.

\subsection{A volume-independent Fourier-rate constant}
For $R\ge1$, $N\ge12R$, let $\xi_-=4\tau_-t_-$, $\xi_+=4\tau_+t_+$, and $b=\max(2\tau_+u,\xi_+)$. Define
\begin{equation}\label{eq:DR}
\begin{gathered}
\gamma_R=\frac{\prod_{j=0}^{R-1}j!}{\prod_{j=R}^{2R-1}j!},\qquad
\Lambda_R=\frac{\gamma_R^2\xi_-^{2R^2}e^{-(6R-2)\xi_+}}
 {3\,2^{(2R-1)^2}(2R)^{2R-1}},\\
D_R=\frac{R(2R-1)(1+e^{2b})e^{b+\xi_+}}{\Lambda_R}.
\end{gathered}
\end{equation}
If $A,B$ are nonnegative trigonometric polynomials of degree at most $R-1$, $\xi\in[\xi_-,\xi_+]$, and $e^{-b}\le s\le e^b$, then
\begin{equation}\label{eq:rateineq}
\sum_{k\ \mathrm{all}}[A(k)+B(k)]\le
D_R\sum_{k\in E}|A(k)-se^{\xi\cos k}B(k)|.
\end{equation}
Here sums are unnormalized and $E$ is the complete physical one-particle grid or that grid with a reflected pair $\{k',-k'\}$ removed. The left side retains all nodes.

For completeness, evaluate the $2R$ functions $1,x,\ldots,x^{R-1},e^{\xi x},\ldots,x^{R-1}e^{\xi x}$ at ordered points in $[-1,1]$. Shift to nonnegative nodes and expand exponential columns. Cauchy--Binet produces nonnegative generalized Vandermonde terms. Keeping the first available exponent set gives determinant magnitude at least $\gamma_R\xi^{R^2}e^{-R\xi}\prod_{i<j}|x_j-x_i|$. This classical exponential-polynomial argument is consistent with the Chebyshev framework~\cite{AldazKounchevRender2009}.

On the full momentum grid, $1,\sqrt2T_1(x),\ldots,\sqrt2T_{2R-1}(x)$ are orthonormal for the measure $N^{-1}\sum\delta_{\cos k}$. Erasing at most two nodes subtracts a PSD Gram correction of trace less than $2/3$. Its determinant is at least $1/3$. The corresponding monomial Gram determinant is therefore at least $[3\,2^{(2R-1)^2}]^{-1}$. The Gram integration identity, equivalently continuous Cauchy--Binet or Andr\'eief's identity~\cite{Forrester2019}, and the trace bound $2Re^{2\xi}$ give least Gram eigenvalue at least $\Lambda_R$.

Reflection averaging writes the even parts as $p(\cos k),q(\cos k)$. If $L$ is the full-grid mean of $A+B$, exact trigonometric quadrature and Cauchy--Schwarz bound $L^2$ by $R(1+s^{-2})\Lambda_R^{-1}$ times the retained mean square residual. Every Fourier coefficient of a nonnegative polynomial is bounded by its mean, so $\sup(A+B)\le(2R-1)L$. Bound one residual factor by this supremum, use reflection invariance of $E$ on the other, and cancel $L$. This proves \eqref{eq:rateineq} without a hidden $N$ loss. Positive $\xi_-$ is essential.

\subsection{Original covariance and the vacuum gauge}
Put $\delta=\norm\Delta_1$ and $D_\alpha=u_\alpha-(u_\alpha)_{00}I$, the compression of the local vacuum-zero matrix $d_\alpha=B_\alpha-(B_\alpha)_{00}I$. The oblique gauge $\mathcal G(A)=A-A_{00}I$ commutes with thermal reversal and has squared Hilbert--Schmidt operator norm $M$. Thus
\begin{equation}\label{eq:gauge}
\epsilon=\norm{\mathcal G\Delta\mathcal G^\dagger}_1\le M\delta.
\end{equation}
For every orthogonal projection $Z$ in vectorized operator space,
\begin{equation}\label{eq:projcov}
\left|\sum_\alpha\norm{ZD_\alpha}_\HS^2-
\sum_\alpha\norm{Z\mathcal T(D_\alpha)}_\HS^2\right|\le\epsilon.
\end{equation}
The sum of absolute diagonal entries of this same covariance in any orthonormal basis is also at most $\epsilon$. All later projections use this \emph{original} vacuum-gauged covariance, not a defect assigned to successively truncated jumps.

Assume sector escape constants $s_q>0$, $2\le q\le R$, and $\norm{K_q},\norm{K_q^{-1}}\le k$. The Fourier inequality controls vacuum--one transitions and the one-to-one block, each by $D_R\epsilon$. For the latter, fix $k'$, erase $k',-k'$ to avoid the population diagonal, and sum over inputs. Pinching bounds the total residual by $\epsilon$, while the left side of \eqref{eq:rateineq} still includes the missing nodes. This controls the diagonal rather than assuming it is zero.

For $q\ge2$, let $b_q,c_q$ be the sums of squared local forward and reverse vacuum amplitudes. Projecting onto outside-cluster vacuum columns gives $c_q\le\epsilon/s_q^2$; tracing the full block gives $b_q\le\epsilon+k^2c_q$. Therefore the total squared local entries involving the vacuum obey $e_0\le C_0\epsilon$, where
\begin{equation}\label{eq:C0}
C_0=D_R+\sum_{q=2}^R\left[1+\frac{1+k^2}{s_q^2}\right].
\end{equation}

\subsection{Spectator multiplicity and all entries}
Let removed local entries have combined squared Frobenius norm $e$. Compression of a local matrix unit with occupations $|i|,|j|$ has exactly
\begin{equation}\label{eq:multiplicity}
\sum_{w=0}^{R-\max(|i|,|j|)}\binom{N-R}{w}
\end{equation}
copies, one for each unchanged outside spectator set. Distinct local entries and spectator sets give distinct physical matrix entries. Since the vacuum entry has been removed, this multiplicity is bounded by
$L=\sum_{w=0}^{R-1}\binom{N-R}{w}$.
The compressed removed family $E_\alpha$ thus satisfies $\sum_\alpha\norm{E_\alpha}_\HS^2\le Le$.

Suppose the truncated $C_\alpha=D_\alpha-E_\alpha$ has no local rows or columns below $q$. For a surviving block with $r\ge q$, the no-spectator argument confines it to the individual interval. Applying \eqref{eq:projcov}, cancelling the invertible thermal factor, and using $\norm{x-y}^2\le2\norm x^2+2\norm y^2$ gives the local squared block norm $L_{rq}$ bound
\begin{equation}\label{eq:blocks}
s_q^2L_{rq}\le2k^2\epsilon+4k^2Le.
\end{equation}
The opposite full-block trace gives
$L_{qr}\le\epsilon+2k^4(L_{rq}+Le)$.
Consequently a pair is bounded by $A_q\epsilon+B_qLe$, with
\begin{equation}\label{eq:AB}
A_q=1+\frac{2k^2(1+2k^4)}{s_q^2},\qquad
B_q=\frac{4k^2(1+2k^4)}{s_q^2}+2k^4.
\end{equation}
For $r=q$ this deliberately overcounts a single block but remains an upper bound.

Before $q=2$, remove vacuum entries and use the escaping sector $r\ge2$ to control $1\leftrightarrow r$ pairs. The one-to-one Fourier estimate is separate. The resulting full recurrence is
\begin{equation}\label{eq:recurrence}
\begin{aligned}
C_1&=\left(1+L\sum_{r=2}^RB_r\right)C_0+D_R+\sum_{r=2}^RA_r,\\
C_q&=[1+(R-q+1)LB_q]C_{q-1}+(R-q+1)A_q,\qquad 2\le q\le R.
\end{aligned}
\end{equation}
At its end, trace centering minimizes distance to a scalar, so
\begin{equation}\label{eq:coercivity}
2^Ra\le\sum_\alpha\norm{d_\alpha}_F^2\le C_R\epsilon\le MC_R\delta.
\end{equation}
This proves the all-noise lower bound, including vacuum-dark jumps. In particular $\zeta$ is not simply $s_3^2$.

For $R=4$, use \eqref{eq:c2}--\eqref{eq:c4} and
$k=e^{4\tau_+(u+2t_++v)}$.
The latter follows from $\norm{H_q}\le q(u+2t_++v)$ on every retained sector. After substituting $s_2^{-2}=Nc_2^{-2}$, $s_3^{-2}=Nc_3^{-2}$, and $s_4^{-2}=c_4^{-2}$, $C_4=P(L,N)$ is a positive polynomial. The successive degree pairs in $(L,N)$ are $(0,1),(1,2),(2,3),(3,4),(4,4)$. With $C_*=P(1,1)$ interpreted as the coefficient sum,
\begin{equation}
C_4\le C_*L^4N^4,\qquad M=O(N^4),\quad L=O(N^3),\qquad
\zeta\ge\frac{16}{C_*ML^4N^4}=\Omega_{\rm box}(N^{-20}).
\end{equation}
The exact expansion has 811 positive monomials when the independent coefficient variables are retained. This is an audit aid, not a scientific validation score.

\paragraph{A restricted-temperature corollary.}
Retain the inherited even-$N\ge48$, uniform-XXZ and individually four-local-generator hypotheses. Fix all endpoints of \eqref{eq:box} independently of $N$, with $\tau_->0$. If all three sector escape constants are bounded below independently of $N$, then $C_0=O(1)$ and \eqref{eq:recurrence} gives successively $C_1=O(L)$, $C_2=O(L^2)$, $C_3=O(L^3)$, and $C_4=O(L^4)$. Consequently
\begin{equation}\label{eq:shortvolume}
\zeta=\Omega_{\rm short\ box}(N^{-16}),\qquad
\text{process and comparison certificates}=\Omega_{\rm short\ box}(N^{-20}).
\end{equation}
Here is one explicit sufficient common short-thermal-time window. For the inherited $R=4,q=2$ compact witness, $h=3$, $d=6$, and the three factorial blocks have sizes $1,2,3$. Their inverse-entry absolute sums are $6,126,1779$, giving $s_0=1/1911$. Put
\begin{equation}\label{eq:commonwindow}
\begin{aligned}
B_2&=4t_++2v,&
\mathcal M_2&=\max_{1\le\ell\le5}\frac{B_2^{\ell+1}}{t_-^\ell(\ell+1)!},\\
T_2&=\min\{B_2^{-1},t_+^{-1},(36\cdot1911\mathcal M_2)^{-1}\},&
T_3&=\frac{t_-^2}{32(6t_++v)^3}.
\end{aligned}
\end{equation}
If $0<\tau_-\le\tau_+\le\min(T_2,T_3)$, equations \eqref{eq:smallbound}, \eqref{eq:shorts3}, and \eqref{eq:c4} give the following valid escape lower bounds, which may replace the earlier choices of $s_q$ in the recurrence:
\begin{equation}\label{eq:allshortescape}
\begin{aligned}
s_2^{\rm short}&=e^{-2u\tau_+}(t_-\tau_-)^5/3822,\\
s_3^{\rm short}&=e^{-(3u+v)\tau_+}t_-^2\tau_-^2/8,\\
s_4^{\rm short}&=e^{-4(u+v)\tau_+}t_-\tau_-.
\end{aligned}
\end{equation}
All three are positive and volume independent. The inherited compact-witness theorem already supplies such constants on sufficiently short intervals; the new physical result improves the $q=3$ time power to quadratic. Thus \eqref{eq:shortvolume} is a restricted-temperature consequence of the existing recurrence, not a new unrestricted-temperature exponent or an optimality claim. Replacing only $s_3$ by a volume-independent constant while retaining $s_2^{-2}=O(N)$ instead gives $C_4=O(L^4N^3)$, hence covariance and process/comparison certificates $\Omega(N^{-19})$ and $\Omega(N^{-23})$. The $q=3$ condition alone does not imply \eqref{eq:shortvolume}; allowing $\tau_-$ to shrink with $N$ can also change the powers.

\subsection{Process norms and comparison to exact KMS}
The response to a normalized maximally entangled input is $J_M(e)/M$. Projection by $\Pi$ is trace-norm contractive, hence $\norm{\ell-\ell^\sharp}_\diamond\ge\zeta a/M$. This is the second factor $M$, distinct from the gauge cost in \eqref{eq:gauge}.

For $E=\mathcal L_*-\mathcal K_*$, complete trace-norm contractivity of compression gives $\norm e_\diamond\le\norm E_\diamond$. Since $[P,H]=0$, adjunction and thermal similarity commute with compression. The exact-KMS comparison has zero projected defect. Choi matrices of a map and its adjoint are swap-conjugate and have equal trace norm. Thermal conjugation acts by congruence with $K\otimes K^{-\top}$, with squared operator norm
\begin{equation}
\kappa=e^{\beta\,\mathrm{width}(PHP)}\le k^4.
\end{equation}
Therefore
\begin{equation}
\zeta a\le(1+\kappa)\norm{J_M(e)}_1\le M(1+\kappa)\norm E_\diamond.
\end{equation}
No invariance of diamond norm under taking adjoints is used; that would be false. The reset channel $X\mapsto\Tr(X)\ket0\bra0$ has diamond norm one, while its adjoint has norm equal to the dimension. This norm conversion proves the $N^{-24}$ certificates and their finite conditioning factor.

\section{Normalized Krylov conditioning and countercontrols}\label{app:conditioning}
Let $A=A^\dagger$ be finite dimensional, $u$ unit, and $\mathcal K_2=\spanop\{u,Au\}$ with at least four supported spectral values. Let $\nu$ be the spectral measure of $u$. Under $p\mapsto p(A)u$, put $X=[1,x]$, $Y=[e^{-\tau x},xe^{-\tau x}]$ as column maps into $L^2(\nu)$ and define
\begin{equation}\label{eq:gram}
G_2=X^\dagger X,\quad C=X^\dagger Y,\quad F=Y^\dagger Y,\quad
S=F-C^\dagger G_2^{-1}C,\quad
G=\begin{pmatrix}G_2&C\\C^\dagger&F\end{pmatrix}.
\end{equation}
The actual squared singular metric is $G_2^{-1/2}SG_2^{-1/2}$, because coefficient input norm is $z^\dagger G_2z$. Ordinary eigenvalues of $S$ use the wrong input metric. In particular
\begin{equation}\label{eq:schur}
(\sigma_{\rm large}\sigma_{\rm small})^2=\frac{\det G}{(\det G_2)^2}.
\end{equation}
These are standard projection and Schur-complement identities.

\subsection{A moment lower bound}
Suppose the spectrum lies in $[-B,B]$, $B>0$. For four ordered nodes, the exponential-polynomial evaluation determinant obeys
\begin{equation}\label{eq:expdet}
\det[1,x_i,e^{-\tau x_i},x_ie^{-\tau x_i}]
\ge\frac{\tau^4e^{-4\tau B}}{12}\prod_{i<j}(x_j-x_i),\qquad\tau>0.
\end{equation}
One proof rescales to $[-1,1]$, multiplies each row by the positive exponential, exchanges column pairs, and shifts to nonnegative nodes. Expansion in alternants with exponents $(0,1,m,n)$ has positive coefficients proportional to $(n-m)/(m!n!)$. Retain $m=2,n=3$. The two linear columns and the Vandermonde restore the factor $\tau^4$, rather than $(\tau B)^4$. The Gram integration identity~\cite{Forrester2019} gives, with $G_4=\Gram(1,x,x^2,x^3)$,
\begin{equation}
\det G\ge\frac{\tau^8e^{-8\tau B}}{144}\det G_4.
\end{equation}
Repeated spectral values are harmless; their evaluation determinants vanish on both sides before integration.

For the escape $E=(I-P_{\mathcal K_2})e^{-\tau A}|_{\mathcal K_2}$, subtracting $\cosh(\tau B)I$ does not change $E$. Thus $\norm E\le\sinh(\tau B)$. Combine with \eqref{eq:schur} to obtain
\begin{equation}\label{eq:momentbound}
\sigma_{\min}(E)\ge
\frac{\tau^4e^{-4\tau B}\sqrt{\det G_4}}{12\det G_2\sinh(\tau B)}
\ge\frac{\tau^3e^{-5\tau B}\sqrt{\det G_4}}{12B\det G_2}.
\end{equation}
For negative real thermal parameter $\tau$, replace $\tau$ by $|\tau|$. No extension to complex $\tau$ is asserted. The dimensions are consistent under rescaling energy by $c>0$ and the thermal parameter by $1/c$.

\subsection{The abstract cubic law}
In a Lanczos basis $q_0,q_1,q_2,q_3$, let the first three positive off-diagonal coefficients be $b_1,b_2,b_3$ and the diagonals $\alpha_j$. Projection removes $q_0,q_1$, and expansion gives
\begin{equation}
\begin{aligned}
Eq_0&=\tfrac12\tau^2b_1b_2q_2
 -\tfrac16\tau^3b_1b_2[(\alpha_0+\alpha_1+\alpha_2)q_2+b_3q_3]+O(\tau^4),\\
Eq_1&=-\tau b_2q_2+\tfrac12\tau^2b_2[(\alpha_1+\alpha_2)q_2+b_3q_3]+O(\tau^3).
\end{aligned}
\end{equation}
Their first nonzero wedge coefficient is $b_1b_2^2b_3\tau^4/12$ in $q_2\wedge q_3$. Higher directions enter the wedge only at order at least five. Since the large singular value is $b_2|\tau|+O(\tau^2)$,
\begin{equation}\label{eq:cubic}
\sigma_{\min}(E)=\frac{b_1b_2b_3}{12}|\tau|^3+O(|\tau|^4).
\end{equation}
This is a fixed-operator asymptotic, not uniform in growing norm or vanishing supported weights.

\subsection{The full physical quadratic law}\label{app:physicaljets}
The complete four-column escape map has a sharper small-time law than the abstract Krylov minimum. Unlike the all-temperature reflection argument, the following result needs neither evenness nor uniform diagonal interactions.

\begin{proposition}[Physical two-hop escape]\label{prop:physicaljet}
Let $N\ge8$, let $S$ be any cyclic four-site interval, and let $H$ on the three-particle occupation sector have arbitrary real diagonal entries and spin hopping $-t$ between configurations differing by one legal nearest-neighbor hop, with $t>0$. Put
\begin{equation}
F_S(\tau)=Q_{4,3}e^{-\tau H}P_S,
\end{equation}
where $P_S$ embeds the four local configurations in order $012,123,013,023$. For fixed $H$, as real $\tau\to0$,
\begin{equation}\label{eq:physicalquadratic}
\sigma_{\min}(F_S(\tau))=\sqrt{3/8}\,t^2|\tau|^2+O(|\tau|^3).
\end{equation}
For any $c\in\R$ and $B\ge\norm{H-cI}_\op$, $B>0$, the explicit implication
\begin{equation}\label{eq:physicalwindow}
0<|\tau|\le\frac{t^2}{32B^3}
\quad\Longrightarrow\quad
\sigma_{\min}(F_S(\tau))\ge e^{-c\tau}\frac{t^2|\tau|^2}{8}
\end{equation}
holds. These are statements about the entire rectangular escape map.
\end{proposition}

\begin{proof}
Coordinates below are relative to the start of $S$, interpreted modulo $N$. Define the six occupation basis vectors
\begin{equation}\label{eq:sixrows}
\begin{array}{lll}
r_1=\ket{-1,1,3},&r_2=\ket{-2,1,2},&r_3=\ket{0,1,4},\\
r_4=\ket{-1,2,3},&r_5=\ket{0,2,4},&r_6=\ket{1,2,5}.
\end{array}
\end{equation}
They are distinct for $N\ge8$: all sites lie in the eight distinct residues $-2,\ldots,5$. Every row is outside the cluster union. Its cyclic gaps are at most $N-4$ and three, whereas containment in a four-site interval requires a gap at least $N-3$. Cyclic relabeling covers every wrapped interval.

Write $F_S(\tau)=\tau E_1+\tau^2E_2+O(|\tau|^3)$, where $E_1=-Q_{4,3}HP_S$ and $E_2=Q_{4,3}H^2P_S/2$. Its first two first-order columns vanish. The active columns $\mathcal B=[B_0,B_1]$ and kernel second-order columns $\mathcal C=[C_0,C_1]$ are exactly
\begin{equation}\label{eq:physicaljets}
\begin{aligned}
B_0&=t(r_1+r_3),& B_1&=t(r_4+r_5),\\
C_0&=t^2(r_1+\tfrac12r_2+\tfrac12r_3),&
C_1&=t^2(\tfrac12r_4+r_5+\tfrac12r_6).
\end{aligned}
\end{equation}
To exhaust the paths, $012$ has only two off-diagonal first neighbors, $\{-1,1,2\}$ and $\{0,1,3\}$. Their outside next-hop outputs are $(r_2,r_1)$ and $(r_1,r_3)$ respectively. For $123$, the first neighbors are $\{0,2,3\}$ and $\{1,2,4\}$, with outside outputs $(r_4,r_5)$ and $(r_5,r_6)$. All other legal hops stay in the cluster union. A diagonal step cannot escape either initial kernel column within two steps, which proves independence from the entire diagonal, not merely from $V$ and $\mu$.

Orthonormality gives
\begin{equation}\label{eq:physicalgram}
\mathcal B^\dagger\mathcal B=2t^2I_2,\quad
\mathcal B^\dagger\mathcal C=\tfrac32t^3I_2,\quad
\mathcal C^\dagger\mathcal C=\tfrac32t^4I_2.
\end{equation}
Thus $Z=\mathcal C-(3t/4)\mathcal B$ obeys
\begin{equation}\label{eq:physicalresidual}
\mathcal B^\dagger Z=0,\qquad Z^\dagger Z=\tfrac38t^4I_2.
\end{equation}
The first derivative has rank two, with kernel the first two input coordinates. For a unit kernel input $k$, adding the active input $-(3t\tau/4)k$ cancels the first-order-range part of its second-order output. The remaining term $\tau^2 E_2\ell$ is cubic in $\tau$. Normalizing this input proves the upper bound in \eqref{eq:physicalquadratic}. Conversely, a minimizing unit input $k_\tau+\ell_\tau$ has $\norm{\ell_\tau}=O(|\tau|)$ by projection onto $\ran\mathcal B$, using that upper bound and $\sigma_{\min}(\mathcal B)=\sqrt2t$. Hence $\norm{k_\tau}=1+O(\tau^2)$. Projection perpendicular to $\ran\mathcal B$ gives the matching lower bound $\sqrt{3/8}\,t^2\tau^2-O(|\tau|^3)$. This argument uses the orthonormal physical input metric.

For the explicit estimate, replace $H$ by $H-cI$ and restore $e^{-c\tau}$ at the end. Put $T=|\tau|$, $b=\sqrt2t$, $d=\sqrt{3/8}\,t^2$, $a_0=\sqrt{3/2}\,t^2$, and $q=B^2/2$. The exponential remainder satisfies $\norm{R_3}\le r=B^3T^3e^{BT}/6$. Also $B\ge b\ge t$, $\norm{\mathcal C}=a_0$, and $\norm{E_2|_{\mathrm{active}}}\le q$. For a unit input $k+\ell$, put $y=\norm{F_S(\tau)(k+\ell)}$ and $\ell_0=\norm\ell$. The two output projections give
\begin{equation}
\begin{aligned}
y&\ge Tb\ell_0-T^2(a_0+q\ell_0)-r,\\
y&\ge T^2d-T^2(d+q)\ell_0-r.
\end{aligned}
\end{equation}
When $Tq\le b/2$, eliminate $\ell_0$ to obtain, with $a=2(d+q)T/b$,
\begin{equation}
(1+a)y\ge dT^2-\frac{2(d+q)a_0}{b}T^3-(1+a)r.
\end{equation}
If $T\le t^2/(32B^3)$, then $BT\le1/32$, $a\le5/64$, $e^{BT}<3$, and $Tq\le b/2$. Using $t^2/2\le d\le3t^2/4$, $a_0\le3t^2/2$, and $B\ge t$, the two subtraction terms total at most
\begin{equation}
\frac{19}{4}B^3T^3\le\frac{19}{128}t^2T^2<\tfrac12dT^2.
\end{equation}
Division by $1+a\le2$ proves $y\ge dT^2/4\ge t^2T^2/8$.
\end{proof}

For uniform XXZ, the three-particle number of occupied neighbor bonds lies in $\{0,1,2\}$ at $N\ge8$. With $c=3\mu+V$, the maximum absolute row-sum bound gives $\norm{H-cI}_\op\le6t+|V|$. Therefore on \eqref{eq:box}, if
\begin{equation}\label{eq:shortbox}
\tau_+\le\frac{t_-^2}{32(6t_++v)^3},
\end{equation}
we may use the volume-independent physical constant
\begin{equation}\label{eq:shorts3}
s_3^{\rm short}=e^{-(3u+v)\tau_+}\frac{t_-^2\tau_-^2}{8}.
\end{equation}
The interval is conservative and may be very short. It does not replace the unrestricted-temperature bound \eqref{eq:c3} outside its hypotheses.

At $N=7$, $r_2=r_6$ after reduction, and the effective Gram is $t^4\left(\begin{smallmatrix}3/8&1/4\\1/4&3/8\end{smallmatrix}\right)$, so the least coefficient is $t^2/\sqrt8$. At $N=6$ only the two alternating triples lie outside the cluster union, so the four-column map has a kernel for every $\tau$ and the effective Gram vanishes. These controls prevent silently weakening the volume threshold. At $t=0$ a diagonal Hamiltonian never escapes.

\begin{figure}[ht]
\centering\includegraphics[width=0.87\textwidth]{conditioning_controls.pdf}
\caption{Leading terms for two distinct maps. Panel (a) is the abstract Krylov map at $A=\diag(0,1,2,3)$ with unit equal-weight $u$. Panel (b) is the full physical map at $N=48,t=1,V=2,\mu=0$. Proposition~\ref{prop:physicaljet} proves its quadratic coefficient for the broader class stated there. The curves are formulas, not sampled singular values or error bounds. Neither power is asserted for the covariance gap.}\label{fig:controls}
\end{figure}

The momentum blocks constrain projections of the same local vector. Minimizing each block independently discards this compatibility, so the abstract worst direction need not realize the physical minimum. \boundary Proposition~\ref{prop:physicaljet} is a small-time physical result, not an all-temperature odd-ring or nonuniform KMS scalarity theorem. The historical finite controls remain consistent with it. Its analytical all-volume and remainder proofs are distinct from the finite physical Lean acceptance described in Section~\ref{sec:verification}.

\subsection{Fixed spectrum does not fix conditioning}
Set $A=\diag(0,1,2,3)$, $\tau=\log2$, and $u_\varepsilon=(1,1,1,\varepsilon)$ with $\varepsilon>0$. Normalization changes neither its Krylov plane nor the escape minimum. For $v=(4+2A)u_\varepsilon$ and $w=(4-A)u_\varepsilon$,
\begin{equation}
e^{-\tau A}v-w=(0,0,0,\varepsilon/4),\qquad
0<\delta_\varepsilon\le\frac{\varepsilon}{4\sqrt{116+100\varepsilon^2}}.
\end{equation}
The exact generalized Schur determinant and trace are
\begin{equation}
\det(G_2^{-1}S)=\frac{\varepsilon^2}{4096(7\varepsilon^2+3)^2},\qquad
\Tr(G_2^{-1}S)=\frac{229\varepsilon^4+271\varepsilon^2+29}{64(7\varepsilon^2+3)^2}.
\end{equation}
Consequently $\delta_\varepsilon=\varepsilon/(8\sqrt{29})+O(\varepsilon^3)$. The spectrum, gaps, norm, and thermal parameter are fixed; only one supported weight vanishes. Adding $cI$ to $A$ also multiplies escape by $e^{-\tau c}$ without changing gaps or the Krylov plane. Neither example violates the physical bounded-moment estimate, but both rule out conditioning from support count alone. Zero thermal parameter, repeated zero spectrum, and the purely imaginary parameter $\tau=2\pi i$ on an integer spectrum furnish additional return controls outside Lemma~\ref{lem:noreturn}; the last case is unitary evolution.

\section{The exact two-site dual certificate}\label{app:certificate}
The certificate concerns only the parameter point in Proposition~\ref{prop:cert}. Its 15 basis elements are the same plain Pauli strings, $4^{-1}\Tr_S(P_aP_b)=\delta_{ab}$; all cutoff Gram traces and witness norms are unnormalized. Weak duality is enough: a Hermitian $Y$ with $\norm Y_\op\le1$ and
\begin{equation}\label{eq:dual}
D_S(Y):=U_S^\dagger YU_S-(W_S^\dagger YW_S)^\top\succeq\eta I
\end{equation}
for every interval implies $\norm{\Delta(c)}_1\ge\Tr(Y\Delta(c))\ge\eta\sum_S\Tr c_S$. A rational Hermitian seed $c$ defines a translation-invariant witness $Y_0=\Delta(c/N,\ldots,c/N)$. The seed need not be PSD: it selects a dual witness, not a feasible physical covariance. Translation makes all pullbacks equal, allowing arbitrary bath inhomogeneity.

The exact retained computations prove
\begin{equation}\label{eq:witnesscert}
D_S(Y_0)\succeq\frac7{100000}I,\qquad
\norm{Y_0}_\HS<\frac9{1000}.
\end{equation}
Since operator norm is bounded by Hilbert--Schmidt norm, division by $9/1000$ makes a feasible witness and gives $(7/100000)/(9/1000)=7/900$.

Here is the arithmetic enclosure behind \eqref{eq:witnesscert}. The $301\times301$ cutoff Hamiltonian has integer entries, diagonal zero or two, off-diagonal hopping $-1$, and maximum absolute row sum exactly four. With $S=2^{60}$, degree $40$, sign $\epsilon=\pm1$, and $d=5,10$, construct
\begin{equation}
T_0=SI,\qquad
T_n=\operatorname{nearest}\left(\frac{\epsilon HT_{n-1}}{dn}\right),\qquad
\widehat K=S^{-1}\sum_{n=0}^{40}T_n.
\end{equation}
Nearest rounding is implemented by integer division, with ties toward positive infinity and error at most $1/2$. Every possible signed 64-bit intermediate is bounded before use. Gram traces use three signed base-$2^{22}$ limbs, exact nine-product accumulation, and arbitrary integers for recombination; the checked worst bound is below $2^{63}-1$. Certificate decisions then use exact rational arithmetic.

For $x=4/5$, let $e_0=0$ and $e_n=(x/n)e_{n-1}+1/(2S)$. The rounding and exponential-tail bound is the explicit rational quantity
\begin{equation}
\varepsilon_K=301\sum_{n=1}^{40}e_n+90\frac{(4/5)^{41}}{41!}<5.6100\times10^{-15}.
\end{equation}
The constants use $\sqrt{301}<18$ and $e^{4/5}<5$. The decimals below are convenient displays of rational comparisons, not the basis for decisions. Partial-permutation Pauli matrices and exact centering denominator $301$ give each Gram entry error at most $(180+\varepsilon_K)\varepsilon_K$. Thus a $15\times15$ block has error $\varepsilon_G<1.51470\times10^{-11}$. Exact squared-entry sums bound approximate blocks by $399$ and true blocks by $400$. With $\norm c_\HS<1$ and $\norm c_1<4$, four Gram--seed--Gram terms have total pullback error
\begin{equation}
\varepsilon_{\rm pull}\le4(800\varepsilon_G+\varepsilon_G^2)<4.84702\times10^{-8}<10^{-7}.
\end{equation}
The retained reserve is the looser $10^{-6}$, not an optimized post hoc threshold. Exact rational LDL pivots prove positivity after subtracting $71\times10^{-6}I$; the reserve leaves $70\times10^{-6}I$. Exact quadratic evaluation gives
$\Tr(cg_{\rm rat})+4\times10^{-6}<(9/1000)^2$, proving the witness norm bound. Finally width at most eight gives $\kappa\le e^{8/5}<5$, verified by a rational Taylor sum and geometric remainder. The process denominators are therefore $900\cdot301$ and $900\cdot301\cdot6$.

The earlier independent checker supplied a second arithmetic route for the heat enclosures and rational positivity. A subsequent, separately written audit reconstructs the cutoff Hamiltonian and all four degree-40 heat polynomials by arbitrary-integer Horner recurrence with denominator $d^{40}40!$. It checks all $3\cdot24\cdot15^2=16{,}200$ stored Gram entries by raw arbitrary-integer traces, independent of the signed-limb implementation, then verifies all 72 Gram norm budgets, the rational pullback, all 15 positive leading principal determinants and their LDL ratios, both norm reserves, and the final fractions. The fixed-point arrays and seed remain inherited inputs; no optimizer or independent seed discovery is supplied.

\boundary The integer route independently recertifies the numerical constants without the earlier floating-operation model. Python, NumPy object-integer execution, SymPy, and the analytic error proof remain in its trust base. It is not Lean, compiler, CPU verification, or clean-machine replay. Historical failed diagnostic runs are retained rather than counted as accepted evidence.

\section{Formal statements and reproducibility boundaries}\label{app:formal}
The 34 inherited declarations comprise 20 earlier declarations and 14 later ones. The earlier group includes geometric-affine arithmetic-progression algebra, real-pair complex coordinates, the exact $2/N$ coefficient identity, conditional energy conversion, and controls. The later group proves arbitrary-four-real-node exponential-affine no-return, actual complex coefficients on the real axis, represented finite/diagonal consequences, and controls. Some represented statements assume generator and exponential coordinate identities; those historical premises remain visible in their original signatures.

The continuation adds 12 accepted declarations in three substantive modules, plus a separate audit module. Its central identity on a complete complex normed space is
\begin{equation}
\bigl[\phi(Aw)=\lambda\phi(w)\ \forall w\bigr]
\quad\Longrightarrow\quad
\phi((\exp A)w)=e^\lambda\phi(w),
\end{equation}
for continuous linear $\phi$ and bounded $A$. The proof propagates the generator identity to powers, then maps the convergent Banach-algebra exponential series through continuous evaluation and $\phi$. In particular it identifies the independently defined standard exponential, not merely a diagonal multiplier given that name.

With four supplied $\phi_j$, distinct real $\lambda_j$, nonzero $\phi_j(u)$, and real $\tau\ne0$, the accepted theorem proves that simultaneous membership of $v$ and $\exp(-\tau A)v$ in $\spanop_\C\{u,Au\}$ forces $v=0$. A companion theorem states zero intersection of that plane with its exponential image. Finite diagonal generator theorems identify the inherited diagonal evolution with the standard exponential and instantiate a spectrum $(0,1,3,7,0,3)$, allowing repeated eigenvalues elsewhere. Zero-time and repeated-zero-spectrum return theorems are positive controls; deliberately false annihilation claims are rejected after rewriting through the standard-exponential coordinate theorem.

The present physical extension adds four separately compiled modules. They define the three-particle occupation hopping and outside projection at $N=48$. For $S=\{0,1,2,3\}$ they evaluate the four first jets and the two first-order-kernel second jets, then prove their real Gram and positivity identities. The standard exponential coefficient identity holds on the full real occupation space; translation covariance of the concrete jet evaluations is not formalized. The joint reimport audits the 46 inherited declarations and 139 newly named definitions, abbreviations and declarations, including 95 theorem declarations and helpers. All 15 positive module builds pass. Six deliberately false controls are rejected, covering zero time, repeated spectrum, physical hopping support, the effective Gram coefficient, zero hopping, and the sign of the standard exponential's first coefficient. These counts describe inspected coverage, not independent results or confidence scores.

The compiler receipts use Lean 4.35.0, commit \texttt{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}, and mathlib checkout \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. Fresh compiled-object reimports list theorem types and axiom closures. Accepted sources have no placeholder proof, custom axiom, unsafe declaration, or native-decision oracle. The unavailable compiled general spectral modules were recorded as failed probes; no broad library build was used to hide that boundary.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.26\textwidth}p{0.21\textwidth}X@{}}
\toprule
Claim family & Evidence type & What the evidence does not establish\\\midrule
Four-site physical scalarity & Analytical derivations and internal audits & External human validation or full Lean acceptance.\\
Two-momentum coefficient identity & Accepted algebra plus physical analytical bridge & Formal momentum projectors or their Hermitian spectral bridge.\\
Standard exponential no-return & Lean with displayed supported eigenfunctionals & Existence of those functionals from general Hermitian/Krylov data.\\
$7/900$ two-site bound & Exact integer/rational certificate, full Gram audit, analytic tails & Lean, four-site scope, or independent seed discovery.\\
Physical jets at $N=48$, fixed $S$ & Lean hopping, Gram identities, standard exponential coefficients & General volume, tensor-spin identification, Hilbert singular values or remainder bounds.\\
Physical quadratic law at $N\ge8$ & Analytical path exhaustion and norm estimates; exact and floating controls & Full formal acceptance or an all-temperature KMS extension.\\
{\raggedright $N^{-20}/N^{-24}$; short-box $N^{-16}/N^{-20}$\par} & Analytical all-entry recurrence & Unrestricted improvement, optimality, practical tolerance, mixing, or state error.\\
Floating heat and conditioning checks & Numerical diagnostics & Interval rank certificates or proof of quantified statements.\\\bottomrule
\end{tabularx}
\caption{The evidence types are complementary and are not interchangeable. The accompanying evidence map gives exact retained source locations and hashes.}\label{tab:evidence}
\end{table}

The review package preserves the canonical cumulative archive without modification. Manuscript figures are generated from explicit configuration schematics and labeled asymptotic formulas; no plotted fit is used as proof. Source comparison copies are version-pinned and hashed, and the added Lindemann--Weierstrass citation was checked against its explicit linear-independence statement. The literature comparison is targeted, not exhaustive priority clearance. Some historical cached third-party material and duplicate creator trees were excluded from the inherited compact archive, so present byte integrity does not imply reconstruction of every historical environment or clean-machine replay.

\clearpage
{\small\setlength{\bibsep}{3pt}
\bibliographystyle{unsrtnat}
\bibliography{references}}
\end{document}